\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=27mm,right=27mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Improving the leading constant in the Zarankiewicz problem},
 pdfauthor={Bernardo Quintero},
 pdfsubject={Extremal and spectral bounds for complete bipartite graphs},
 pdfkeywords={Zarankiewicz, Turan number, Charlier polynomials, spectral radius, constant-weight codes}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\one}{\mathbf 1}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\allowdisplaybreaks[1]
\title{\bfseries Improving the leading constant\\in the Zarankiewicz problem}
\author{Bernardo Quintero\\[-1pt]\small\href{mailto:bernardo.quintero@gmail.com}{bernardo.quintero@gmail.com}}
\date{}
\begin{document}
\maketitle
\vspace{-2.3em}
\begin{abstract}
How many ones can a square zero-one matrix contain if no $t$ rows
have $s$ common ones? F\"uredi asked whether his upper bound is
asymptotically sharp. We give a negative answer for every fixed
$t\ge4$ and $s\ge t+2$. With $L=s-t+3$, we reduce the coefficient
of $n^{2-1/t}$ from $(L-2)^{1/t}$ to $(L-\sqrt L)^{1/t}$.
The same improvement holds for the spectral radius of graphs
without $K_{t,s}$. The proof fixes all but two of the forbidden
rows and studies intersections on their common support. Centring
each remaining row at its own mean lets us apply a polynomial
bound even when the rows have different sizes.
\end{abstract}

\section{Introduction}

A single column can contain a one in every row of a large
matrix. The Zarankiewicz problem asks how often many rows can
be dense at once without sharing too many ones.
Write $z(m,n;t,s)$ for the maximum number of ones in an $m$ by $n$
zero-one matrix with no all-one submatrix on $t$ distinct rows
and $s$ distinct columns. The order of both pairs of parameters
matters. Throughout, matrix dimensions and forbidden sizes are
positive integers. Graphs are finite and simple, with at least
two vertices. Constants in error terms may depend on $t,s$ and
on fixed polynomials and norm parameters, independently of $m,n$.

Counting $t$-sets of rows in the support of each column gives
the classical bound of K\H{o}v\'ari, S\'os and Tur\'an \cite{KST},
\[
 z(m,n;t,s)\le (s-1)^{1/t}m n^{1-1/t}+(t-1)n.
\]
For $s\ge t$, F\"uredi \cite[Theorem~2]{Fur} obtained
\begin{equation}\label{eq:furedi}
 z(m,n;t,s)\le (s-t+1)^{1/t}m n^{1-1/t}
                    +t m+t n^{2-2/t}.
\end{equation}
Here we transpose his matrix. His size conditions are $m\ge t$
and $n\ge s$, and the bound holds trivially for smaller dimensions.
F\"uredi observed that the leading term is sharp for square
matrices when $t=2$ or $s=t=3$. He asked whether this extends
to other pairs. Our first theorem rules out sharpness throughout
the following range.

\begin{theorem}\label{thm:main}
For fixed $t\ge4$ and $s\ge t+2$, put
\[
 a=s-t+1,\qquad L=a+2,\qquad c=(L-\sqrt L)^{1/t}.
\]
Then
\begin{equation}\label{eq:rect}
 z(m,n;t,s)\le c m n^{1-1/t}
   +O_{t,s}\big(m n^{1-2/t}+n^{2-2/t}\big).
\end{equation}
\end{theorem}

Since $L>4$, we have $L-\sqrt L<a$. The error in \eqref{eq:rect}
is of lower order when both $n$ and $m/n^{1-1/t}$ tend to infinity.
The term $m n^{1-2/t}$ in this error is larger than the term
$tm$ in \eqref{eq:furedi}. For square matrices both errors are
$O_{t,s}(n^{2-2/t})$.

The proof bounds a moment of the column degrees. Passing from
this moment to an operator norm gives a spectral result.
Babai and Guiduli \cite{BG} obtained the first spectral analogue
of the classical bound. We improve the leading coefficient
$(s-t+1)^{1/t}$ in Nikiforov's estimate \cite[Theorem~1]{Nik}.

\begin{theorem}\label{thm:graph}
Fix $t\ge4$ and $s\ge t+2$. Set $L=s-t+3$ and $c=(L-\sqrt L)^{1/t}$.
Every $n$-vertex $K_{t,s}$-free graph $G$ has adjacency spectral radius
\begin{equation}\label{eq:spec}
 \rho(G)\le c n^{1-1/t}+O_{t,s}(n^{1-2/t}).
\end{equation}
\end{theorem}
Since the average degree is at most $\rho(G)$, the maximum number
of edges satisfies
\begin{equation}\label{eq:ex}
 \ex(n,K_{t,s})\le \tfrac12 c n^{2-1/t}+O_{t,s}(n^{2-2/t}).
\end{equation}

The fact that intersection sizes are integers yields a further
improvement when $L$ is not a square. For $K_{4,7}$ this brings
the matrix coefficient from F\"uredi's $\sqrt2$ down to less than
$1.369576$. Proposition~\ref{prop:cubic} gives the exact expression.
For comparison, the adjacency matrices of the projective norm
graphs of Alon, R\'onyai and Szab\'o \cite[Corollary~6]{ARS},
with isolated vertices added as needed, give
\[
 z(n,n;t,s)\ge(1-o(1))n^{2-1/t}\qquad\text{for }s>(t-1)!.
\]
Thus for $K_{4,7}$ the exponent is sharp and a gap remains
between the constants. For $K_{4,6}$ even the order of
$z(n,n;4,6)$ remains open. See F\"uredi and Simonovits \cite{FS}
for the general background. Recent work of Mubayi \cite{Mub}
and Person \cite{Per} concerns the diagonal case $s=t$ with $t$
allowed to grow.

\paragraph{Why intersections help.}
First take $t=4$. Fix two rows and keep only their $M$ common
columns. Any two remaining rows, viewed as sets of these columns,
meet in at most $L=s-1$ points. If all these sets have the same
size $w$, they form a constant-weight code. This is a natural
setting for the linear programming method of Delsarte and
Levenshtein \cite{Del,Lev,AVZ,BN}.

Why should Poisson polynomials enter the question? In a square
matrix of density about $c n^{-1/4}$, an independent model suggests
$M\approx c^2\sqrt n$ and $w\approx c^3 n^{1/4}$. In particular
$w^2/M\approx c^4$. At this scale the intersection of two
independent uniform $w$-sets has a Poisson limit, as one sees by
computing its factorial moments. This heuristic suggests the
polynomial basis. The proof makes no independence assumption.

Put $x=w^2/M$. Centred incidence vectors and their products give
Gram matrices whose off-diagonal entries approximate the first few
Charlier polynomials of the intersection size at mean $x$.
Positivity of the Gram matrices gives a lower bound on the sum of any
positive combination of these polynomials. For the opposite bound,
one seeks a combination nonpositive at every possible intersection.
The cubic
\[
              (u-L)\big(u-(\sqrt L-1)^2\big)^2
\]
is nonpositive for $u\le L$. At $x=L-\sqrt L$ its constant Charlier
coefficient vanishes and its other three coefficients are positive.
Increasing $x$ by a fixed positive amount makes the constant
coefficient positive too. If there are many more than $M^{3/2}$
rows, this contribution eventually outweighs the diagonal error.

The difficulty is that each pair of rows of sizes $w_i,w_k$ has
its own parameter $w_iw_k/M$. Replacing every size by the minimum
would lose the contribution of the larger rows. Instead, we keep
a linear term measuring the total excess over the target size.
The error from separating the two parameters vanishes whenever
\emph{either} row has the target size. This allows us to absorb
it into the linear term.

\paragraph{Plan of the paper.}
Section~\ref{sec:sets} proves the estimate for unequal sizes.
Section~\ref{sec:transfer} averages it over the first $t-2$ rows
using a tangent line and passes from column degrees to operator
norms. Section~\ref{sec:poly} proves the main theorems and
connects the integer refinement to Kraaijevanger's threshold
factors \cite{Kra}. The extra property needed here is strict
positivity in the Charlier basis.
Section~\ref{sec:higher} constructs higher-degree tests.
Section~\ref{sec:range} determines exactly when the method
improves the leading coefficient for square matrices.

\section{A bound for sets of unequal sizes}\label{sec:sets}

We start with a family of sets whose pairwise intersections
are bounded. The goal is to control their total size.
We use falling factorials because their Poisson averages are
particularly simple. For $j\ge0$ write \mbox{$(u)_j=u(u-1)\cdots(u-j+1)$}, with $(u)_0=1$.
Define monic Charlier polynomials by
\begin{equation}\label{eq:gf}
 G_x(u,z)=e^{-xz}(1+z)^u
 =\sum_{j\ge0}C_j(u;x)\frac{z^j}{j!},
 \qquad
 C_j(u;x)=\sum_{\ell=0}^j\binom j\ell(-x)^{j-\ell}(u)_\ell.
\end{equation}
For $W$ Poisson of mean $x>0$, taking expectations of $G_x(W,z)$ and
$G_x(W,z)G_x(W,w)$ gives $1$ and $e^{xzw}$, respectively. In particular
$\E C_j(W;x)=0$ for $j>0$ and
$\E C_i(W;x)C_j(W;x)=\one_{i=j}j!x^j$.

We use the following polynomial condition for an integer $B\ge1$ and a
real $\lambda>0$. There is a fixed polynomial $F$ of degree $d\ge2$
such that
\begin{equation}\label{eq:test}
 F(u)\le0\quad(u=0,1,\ldots,B),\qquad
 F(u)=\sum_{j=1}^d f_j C_j(u;\lambda),\qquad f_j>0\quad(1\le j\le d).
\end{equation}
In particular its constant coefficient in the Charlier basis is zero.
Strict positivity lets us separate the two row sizes in \eqref{eq:expand}.

We record a comparison that also handles very large sets.
If $b$ sets on $M$ points have pairwise intersections of size at
most $B$ and total size $D$, then
\begin{equation}\label{eq:crude}
 D^2\le M(D+B b^2),\qquad D\le M+b\sqrt{BM}.
\end{equation}
In fact the sum of the squares of the point multiplicities counts
ordered pairs through a point. The diagonal contributes $D$ and
the other pairs contribute at most $Bb^2$. Cauchy's inequality
gives the first estimate, and solving the quadratic gives the
second. Our aim is to replace $B$ under the square root by
$\lambda$ when the family is large.

\begin{lemma}\label{lem:sets}
Let $B\ge1$ be an integer and let $F$ of degree $d\ge2$ satisfy
\eqref{eq:test} at $\lambda>0$. Let $S_1,\ldots,S_b$ be subsets of $[M]$
with $|S_i\cap S_k|\le B$ whenever $i\ne k$. Then
\begin{equation}\label{eq:sets}
 \sum_i |S_i|\le b\sqrt{\lambda M}
             +O_{B,F,\lambda}\big(b+M^{(d+1)/2}\big).
\end{equation}
\end{lemma}

\begin{proof}
Rows below the target $\sqrt{\lambda M}$ need no attention.
We first bound the total excess of rows just above the target.
Trimming larger rows into this range bounds their number.
The estimate \eqref{eq:crude} then bounds their original contribution.
We may assume $M$ large, since bounded $M$ costs $O(b)$.

\emph{Centring.} Write $w_i=|S_i|$, $X_{ik}=|S_i\cap S_k|$, and
$\xi_i(v)=\one_{v\in S_i}-w_i/M$. For $1\le j\le d$ consider the
positive semidefinite matrix
\[
 K_j(i,k)=j![z^j]\prod_{v=1}^M(1+z \xi_i(v)\xi_k(v)).
\]
The matrix $K_j$ is the Gram matrix of the row vectors with coordinates
$\sqrt{j!}\prod_{v\in J}\xi_i(v)$ indexed by the $j$-sets $J\subseteq[M]$.

First consider just the rows
\[
 w_i=\sqrt M\,(\sqrt\lambda+e_i),\qquad 0\le e_i\le \varepsilon,
\]
where $\varepsilon\in(0,1]$ is a small constant chosen below. Write $b_0$ for their
number, assumed positive. All constants in this part are uniform for
$\varepsilon\le1$. Here $K_j(i,i)\le(\sum_v \xi_i(v)^2)^j=O(M^{j/2})$.
For distinct rows, putting $y_{ik}=w_iw_k/M$, we have
\begin{equation}\label{eq:kernel}
 K_j(i,k)=C_j(X_{ik};y_{ik})+O(M^{-1/2}).
\end{equation}
To see this, write $a_v=\xi_i(v)\xi_k(v)$ and
$p_r=\sum_v a_v^r$. Then $p_1=X_{ik}-y_{ik}$ and, for
$2\le r\le d$, we have $p_r=X_{ik}+O(M^{-1/2})$.
The $O(1)$ common coordinates contribute $1+O(M^{-1/2})$ each,
the $O(\sqrt M)$ coordinates in just one set contribute $O(M^{-1})$
each, and all others contribute $O(M^{-2})$ each.
Consequently
\[
 \log\prod_v(1+za_v)=\sum_{r\ge1}(-1)^{r-1}p_r z^r/r
\]
agrees with $X_{ik}\log(1+z)-y_{ik}z$ through degree $d$ up to
coefficient errors $O(M^{-1/2})$. The first $d$ coefficients after
exponentiation are fixed polynomials in these bounded coefficients,
so the errors remain $O(M^{-1/2})$. This gives \eqref{eq:kernel}.

\emph{Separating the row sizes.} The Gram matrix gives control of
a weighted sum of its entries when the weight of a pair factors as
a product of two row weights. We therefore need a product approximation
to each coefficient when we change the Charlier mean from $\lambda$
to $y_{ik}$. For $0\le j\le d$ let
\[
 P_j(\tau)=\sum_{\ell=\max(1,j)}^d
          \binom\ell j f_\ell \tau^{\ell-j}.
\]
The identity $G_\lambda(u,z)=e^{\tau z}G_{\lambda+\tau}(u,z)$ gives
\[
 F(u)=\sum_{j=0}^d P_j(\tau)C_j(u;\lambda+\tau).
\]
Take $\tau=y_{ik}-\lambda=\sqrt\lambda(e_i+e_k)+e_i e_k$.
The constant term is at least $f_1\sqrt\lambda(e_i+e_k)$.
For every $j\ge1$, set $h_j(e)=P_j(\sqrt\lambda e)/\sqrt{f_j}$.
Then
\begin{equation}\label{eq:expand}
 P_j(\tau)=h_j(e_i)h_j(e_k)+O(e_i e_k).
\end{equation}
The difference is a polynomial in $e_i,e_k$ vanishing on
both coordinate axes, since $P_j(0)=f_j>0$. It is therefore divisible
by $e_i e_k$, and the quotient is bounded on $[0,1]^2$.

For $i\ne k$ the Charlier polynomials in this formula are bounded.
Using \eqref{eq:kernel} and \eqref{eq:expand}, we have
\[
 0\ge F(X_{ik})\ge f_1\sqrt\lambda(e_i+e_k)
    +\sum_{j=1}^d h_j(e_i)K_j(i,k)h_j(e_k)
    -O(M^{-1/2}+e_i e_k).
\]
Sum over ordered distinct pairs. Restoring the diagonal makes
every quadratic form nonnegative. Since the $h_j$ are bounded,
the terms we restore have total size
\[
 \sum_i\left(2f_1\sqrt\lambda\, e_i+
       \sum_{j=1}^d h_j(e_i)^2 K_j(i,i)\right)
 =O(b_0M^{d/2}).
\]
With $E=\sum_i e_i$, we obtain
\[
 2f_1\sqrt\lambda\, b_0 E
 \le O\big(E^2+b_0M^{d/2}+b_0^2 M^{-1/2}\big).
\]
Since $E^2\le\varepsilon b_0 E$, we can fix $\varepsilon>0$
sufficiently small and absorb the quadratic error. Thus
\begin{equation}\label{eq:excess}
 \sum_i e_i=O(M^{d/2}+b_0 M^{-1/2}).
\end{equation}

\emph{Larger rows.} Trim each row above this interval
to size $\lfloor(\sqrt\lambda+\varepsilon/2)\sqrt M\rfloor$.
For large $M$ their new excesses $e_i$ are at least $\varepsilon/3$.
If their number is $b_1$, applying \eqref{eq:excess} to these rows alone
gives $b_1\varepsilon/3\le O(M^{d/2}+b_1 M^{-1/2})$.
For large $M$ we can absorb the last term, giving $b_1=O(M^{d/2})$.
By \eqref{eq:crude} the original sizes of these rows sum to at
most $M+b_1\sqrt{BM}=O(M^{(d+1)/2})$.
For the other rows it suffices to add $\sqrt M\,E$ to the target
total $b\sqrt{\lambda M}$. By \eqref{eq:excess} this adds at most
$O(M^{(d+1)/2}+b)$, as required.
\end{proof}

\section{From intersections to matrices}\label{sec:transfer}

The number of ones is the first moment of the column degrees,
up to normalization. Fixing $t-2$ rows first leads instead to
their $(t-1)$st moment. This stronger estimate is what we need for
the spectral bound. All norms below use counting measure.

\subsection{The moment of the column degrees}

\begin{theorem}\label{thm:transfer}
Let $t\ge3$, $s\ge2$, and suppose \eqref{eq:test} holds for $B=s-1$.
Put $N=n^{1/t}$ and $c=\lambda^{1/t}$. If a zero-one matrix $A$ of
size $m$ by $n$ avoids the all-one $t$ by $s$ submatrix, then
\begin{equation}\label{eq:all}
 \norm{A^\top\one}_{t-1}
 \le m N^{1/(t-1)}
 \left(c+O\left(N^{-1}+\frac{N^d}{m}\right)\right).
\end{equation}
In particular the number of ones is at most
\begin{equation}\label{eq:ones}
   m n^{1-1/t}
 \left(c+O\left(N^{-1}+\frac{N^d}{m}\right)\right).
\end{equation}
\end{theorem}

\begin{proof}
Write $\delta_j$ for the column degrees. Since $\sum_j(\delta_j)_t\le(s-1)(m)_t$
and $(\delta_j-t+1)_+^t\le(\delta_j)_t$,
\begin{equation}\label{eq:trivial}
 \norm{A^\top\one}_t\le (s-1)^{1/t}m+(t-1)N.
\end{equation}
By H\"older this proves \eqref{eq:all} when $m\le N^d$, upon
enlarging the implicit constant. Assume henceforth that $m\ge N^d$.
Set $r_j=\delta_j/m$ and $S_\ell=\sum_j r_j^\ell$. Thus
$S_t=O(1)$, $S_{t-1}=O(N)$ and $S_{t-2}=O(N^2)$.

Draw $t-2$ rows independently and uniformly. When they are distinct,
let $M$ be the size of their common support and let $\Gamma$ be the number
of ones in the remaining rows on this support, divided by $m$.
Set both variables to zero on repetitions. Then
\begin{equation}\label{eq:anchor}
 \E M\le S_{t-2},\qquad
 \E \Gamma=\sum_j\frac{(\delta_j)_{t-1}}{m^{t-1}}
       \ge S_{t-1}-\binom{t-1}2\frac{S_{t-2}}m.
\end{equation}
For the second identity draw one more independent row and require
all $t-1$ rows to be distinct. The inequality follows by counting
pairs of equal choices.

Any two remaining rows meet in at most $B$ of the common columns.
One might try to average Lemma~\ref{lem:sets} directly, but its
error involves a high moment of $M$. Instead we majorize
$\sqrt{\lambda M}$ by its tangent at $M=c^{t-2}N^2$. For small
$M$ the error in the lemma is harmless. For large $M$ even the
crude estimate \eqref{eq:crude} lies below this line. More precisely,
\begin{equation}\label{eq:tangent}
 \Gamma\le \frac12\left(c M/N+c^{t-1}N\right)
        +O\big(1+N^{d+1}/m\big).
\end{equation}
For $M\le \kappa N^2$, with $\kappa$ a large fixed constant,
Lemma~\ref{lem:sets} suffices, since
$\sqrt{\lambda M}\le(c M/N+c^{t-1}N)/2$.
For $M>\kappa N^2$ use \eqref{eq:crude} to get
$\Gamma\le \sqrt{BM}+M/m$. For sufficiently large $N$ we have
$1/m\le c/(4N)$, and choosing $\kappa\ge16 B/c^2$ gives
$\sqrt{BM}\le c M/(4N)$. Bounded $N$ can be absorbed in the error
in \eqref{eq:tangent} since $\Gamma\le n$.

Put $U=(S_{t-1}/N)^{1/(t-1)}$. H\"older gives
$S_{t-2}\le N^2 U^{t-2}$. Averaging \eqref{eq:tangent} and using
\eqref{eq:anchor} yields
\[
 U^{t-1}\le \tfrac12(cU^{t-2}+c^{t-1})+
          O(N^{-1}+N^d/m).
\]
For $U\ge c$ the left hand side exceeds the explicit term on the
right by at least $c^{t-2}(U-c)/2$. This proves \eqref{eq:all}.
Summing the degrees by H\"older gives \eqref{eq:ones}.
\end{proof}

\subsection{Arbitrary row weights}

A bound on the vector of column sums controls the image of the
all-one vector. To treat arbitrary weights, we apply the same
bound to a nested sequence of sets of rows.

\begin{corollary}\label{cor:operator}
Under the assumptions of Theorem~\ref{thm:transfer}, let
$1<p\le\infty$, $1\le q\le t-1$ and $1/p+1/p'=1$.
The norm of $A^\top$ from $\ell^p_m$ to $\ell^q_n$ satisfies
\begin{equation}\label{eq:op}
 \norm{A^\top}_{p\to q}
 \le m^{1/p'} n^{1/q-1/t}
 \left(c+O\left(N^{-1}+\frac{N^d+N^{p'}}{m}\right)\right).
\end{equation}
\end{corollary}

\begin{proof}
It suffices by H\"older to take $q=t-1$,
and by nonnegativity to consider nonnegative input vectors $v$.
Reorder the rows so that $v_1\ge\cdots\ge v_m\ge v_{m+1}=0$.
Applying \eqref{eq:all} to the first $i$ rows gives
\[
 \frac{\norm{A^\top\one_{[i]}}_{t-1}}{N^{1/(t-1)}}
 \le (c+D/N)i+D\min\{i,\lceil N^d\rceil\}+DN
\]
with a fixed constant $D>0$, using \eqref{eq:trivial} and H\"older
instead for $i\le N^d$. Multiply by $v_i-v_{i+1}$ and sum.
By the triangle inequality,
\[
 \frac{\norm{A^\top v}_{t-1}}{N^{1/(t-1)}}
 \le \sum_{i=1}^m v_i \left(c+D/N+
  D\one_{i\le\lceil N^d\rceil}+DN\one_{i=1}\right).
\]
The sum of the $p'$th powers of the coefficients on the right is
at most $m(c+D/N)^{p'}+O(N^d+N^{p'})$. H\"older and concavity of
$u^{1/p'}$ on the positive axis now give \eqref{eq:op}.
\end{proof}

The restriction $q\le t-1$ has a simple motivation. At $q=t$ the
matrix with $s-1$ full columns and all others zero has
$\norm{A^\top\one}_t=m(s-1)^{1/t}$. This already prevents the same
improvement at that endpoint. The leading term in \eqref{eq:op}
applies when both $n$ and $m/n^{\max(d,p')/t}$ tend to infinity.

\section{The polynomial bounds}\label{sec:poly}

For $t=4$ the cubic in the introduction gives the required sign
on the grid. Each time we increase $t$ and $s$ by one we must
extend the grid by one while preserving coefficient positivity.
The following two identities from \eqref{eq:gf} do the work.
\begin{align}
 C_{j+1}(u;x)&=(u-x-j)C_j(u;x)-jx C_{j-1}(u;x),\label{eq:rec}\\
 (u)_r C_j(u-r;x)&=\sum_{i=0}^r\binom ri x^{r-i}C_{j+i}(u;x).
 \label{eq:shift}
\end{align}
Here $C_{-1}=0$. The second identity follows by iterating
$u C_j(u-1;x)=C_{j+1}(u;x)+x C_j(u;x)$.
Thus if $F$ satisfies \eqref{eq:test} for $B$, then
$(u)_r F(u-r)$ satisfies it for $B+r$ with the same $\lambda$
and degree $d+r$. The new polynomial vanishes at $0,\ldots,r-1$,
and the positive contributions in \eqref{eq:shift} cover every
degree from $1$ to $d+r$.

\subsection{A cubic and the main theorem}

Take $x=L-\sqrt L$, so that the roots of
$C_2(u;x)=u^2-(2x+1)u+x^2$ are $L$ and $z=(\sqrt L-1)^2$.
The polynomial
\[
 (u-L)(u-z)^2
 =C_2(u;x)(u-z)
 =C_3(u;x)+(x+2-z)C_2(u;x)+2xC_1(u;x)
\]
satisfies \eqref{eq:test} with $B=L$ and $\lambda=x$.

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:graph}]
Use \eqref{eq:shift} with $r=t-4$. Then $B=L+t-4=s-1$ and
$d=t-1$. Theorem~\ref{thm:transfer} gives \eqref{eq:rect},
and \eqref{eq:op} with $m=n$ and $p=q=2$ gives the required norm
bound. The adjacency matrix of a $K_{t,s}$-free simple graph avoids
the prescribed submatrix, since the zero diagonal forces disjoint
label sets in an all-one submatrix. Since its Euclidean operator norm
equals its spectral radius, this proves \eqref{eq:spec}.
\end{proof}

\subsection{The integer refinement}\label{sec:cubic}

In the cubic we used a double root at $z=(\sqrt L-1)^2$. When
$z$ lies strictly between two integers, we may place one root at
each of them. The polynomial changes sign between the two roots,
but no intersection size lies in that interval.

Put $g=\lfloor(\sqrt L-1)^2\rfloor$ and let $\lambda_*(L)$ be the
largest real root of
\begin{equation}\label{eq:cubic}
 u^3-(L+2g-2)u^2+g(g+2L-1)u-Lg(g+1)=0.
\end{equation}
This cubic is Kraaijevanger's \cite[Theorem~5.2]{Kra}.
His result concerns the largest Poisson mean that can be reproduced
on an integer grid. The connection gives both a candidate for
our bound and a way to prove optimality within a specified class.

For $1\le d\le B$, let $T_{B,d}$ be the largest $x$ for which a law
on $\{0,\ldots,B\}$ matches the first $d$ moments of Poisson$(x)$,
or equivalently its first $d$ factorial moments.
This is the optimal threshold factor $R_{B,d}$ of order $d$ and
degree $B$ in the theory of absolute monotonicity \cite{Kra,AH}.
To see the equivalence, let $Q$ denote the probability generating
function. Then $\Phi(v)=Q(1+v/x)$ has degree at most $B$, agrees
with $e^v$ through order $d$ at zero and has all derivatives
nonnegative at $-x$. Conversely, expanding $\Phi(x(z-1))$ in $z$
recovers the law.

\paragraph{A dual bound.}
If $W$ has such a law at $x$, then for every $\lambda<x$,
\[
 \E C_j(W;\lambda)=(x-\lambda)^j>0 \qquad (0\le j\le d)
\]
by \eqref{eq:gf}. A nonzero polynomial of degree at most $d$
with nonnegative Charlier coefficients at $\lambda$ therefore has
positive expectation. It cannot be nonpositive on the grid.
Consequently $T_{B,d}$ is a lower bound on the parameter of
every test of degree at most $d$. To attain that bound in
\eqref{eq:test} we need strict positivity in all positive degrees
up to the degree of the test.

\begin{proposition}[Integer refinement]\label{prop:cubic}
For each integer $L\ge5$, the least $\lambda>0$ for which
\eqref{eq:test} holds with $B=L$ and $d=3$ is the largest real
root $\lambda_*(L)$ of \eqref{eq:cubic}. In fact,
\[
 T_{L,3}=\lambda_*(L)\le L-\sqrt L,
\]
with equality on the right precisely when $L$ is a square.
For all fixed $t\ge4$ and $s\ge t+2$, taking $L=s-t+3$, the
bounds \eqref{eq:rect}--\eqref{eq:ex} hold with
$c=\lambda_*(L)^{1/t}$.
\end{proposition}

\begin{proof}
The value of $T_{L,3}$ and its comparison with $L-\sqrt L$
are due to Kraaijevanger \cite[Theorem~5.2(a),(b)]{Kra}.
We give the sign argument that turns this value into a test for
unequal row sizes. Put $g=\lfloor(\sqrt L-1)^2\rfloor$ and $r=L-g$, so
$2\sqrt L-1\le r<2\sqrt L$. Set
\[
 F(u)=(u-L)(u-g)(u-g-1).
\]
This is nonpositive on the integer grid. If $W$ is Poisson of mean
$x$, then $P(x)=\E F(W)$ is the cubic in \eqref{eq:cubic}, since
$\E(W)_j=x^j$. The coefficient of $C_j(u;x)$ in $F(u)$ is
$P^{(j)}(x)/j!$, as follows by taking expectations at mean $x+v$
and comparing powers of $v$. Writing $y=x-g$ gives
\[
 P(g+y)=y^3-(r-2)y^2+3gy-gr .
\]
At the inflection point $y=(r-2)/3$ its value is
$-2g-2(r-2)^3/27<0$. Hence there is exactly one root to its right,
and both the first and second derivatives are positive at this
root $x=\lambda_*$. This proves \eqref{eq:test}.

Put $x_0=L-\sqrt L$ and $z=(\sqrt L-1)^2$ as before.
Since $z<x_0<L$, there is a unique probability measure of mean
$x_0$ supported on $\{z,L\}$, with both masses positive. It agrees with
Poisson$(x_0)$ through degree three. Indeed, divide a cubic by
$C_2(u;x_0)$. The linear remainder has the same expectation
under both laws. The product of $C_2$ and the linear quotient
vanishes at both nodes and has Poisson expectation zero by
orthogonality. The mass at $z$ is $(L-x_0)/(L-z)$, so
\[
 P(x_0)=\sqrt L\,(z-g)(g+1-z).
\]
Since $x_0-g=r-\sqrt L>(r-2)/3$, this proves the comparison.
Equality holds exactly when $z$ is an integer, equivalently
when $L$ is a square. In that case the two nodes are integers
and the law itself proves optimality. In the nonsquare case the
corresponding law on $\{g,g+1,L\}$ is given in
\cite[Theorem~5.2(b)]{Kra}. The dual bound applies in either case.

Finally, \eqref{eq:shift} with shift $t-4$ lifts the cubic to degree
$t-1$ and grid endpoint $s-1$. The proof of
Theorems~\ref{thm:main} and~\ref{thm:graph} now gives all three
estimates with the refined coefficient.
\end{proof}

Table~\ref{tab:cubic} illustrates the gain. Kraaijevanger's
identity $T_{B,4}=T_{B-1,3}$ \cite[Theorem~5.2(c)]{Kra}
shows that the shifted cubic is optimal among tests of degree at
most $t-1$ for $t=5$ as well as for $t=4$. The same holds for
every $t\ge4$ when $s=t+2$, by $T_{d+2,d}=T_{5,3}$ for $d\ge3$
\cite[Theorem~5.3(a)]{Kra}. For larger gaps a degree-five test
can do better.

\begin{table}[htb]
\centering
\caption{Coefficients of $n^{7/4}$ for $z(n,n;4,s)$, rounded
to six decimal places. Here $L=s-1$. The last column is computed from
\eqref{eq:cubic}. Compare \cite[Table~5.5]{Kra}.}\label{tab:cubic}
\smallskip
\begin{tabular}{crrr}
\toprule
$s$ & F\"uredi & Double root & Integer roots\\
 & $(s-3)^{1/4}$ & $(L-\sqrt L)^{1/4}$ & $\lambda_*(L)^{1/4}$\\
\midrule
6 &1.316074&1.289383&1.275961\\
7 &1.414214&1.372691&1.369576\\
8 &1.495349&1.444536&1.439002\\
9 &1.565085&1.508015&1.503296\\
10&1.626577&1.565085&1.565085\\
\bottomrule
\end{tabular}
\end{table}

\section{Higher degrees and other aspect ratios}\label{sec:higher}

To go beyond the cubic, we use the extremal polynomial of
McEliece, Rodemich, Rumsey and Welch \cite{MRRW} and
Levenshtein \cite{Lev} in the spectral form of Barg and Nogin
\cite[Theorem~2 and Remark~2]{BN}. We choose the Charlier mean
so that the largest zero lands on a prescribed integer. We then
check the strict coefficient signs needed in Lemma~\ref{lem:sets}.

For $h\ge1$, let $R_h(x)$ be the largest eigenvalue of the
symmetric tridiagonal matrix $J_h(x)$ indexed by $0,\ldots,h-1$ with
\[
 J_{j,j}=x+j,\qquad J_{j,j+1}=J_{j+1,j}=\sqrt{(j+1)x}.
\]
By \eqref{eq:rec}, its characteristic polynomial is $C_h(u;x)$.
For $x>0$ the top eigenvector can be chosen strictly positive.
The Rayleigh quotient then shows that $R_h$ is strictly increasing
from $h-1$ to infinity as $x$ runs from zero to infinity.

\begin{theorem}\label{thm:roots}
Fix integers $t\ge3$, $s\ge3$, $2\le d\le s-1$ and
$1\le h\le\lfloor(d+1)/2\rfloor$. Let $\lambda$ be the unique
positive mean for which the largest zero $R_h(\lambda)$ of
$C_h(\,\cdot\,;\lambda)$ satisfies
\begin{equation}\label{eq:root}
 R_h(\lambda)=s-d+2h-2 .
\end{equation}
There is a degree-$d$ polynomial satisfying \eqref{eq:test}
with $B=s-1$ at this mean. In particular, every $m$ by $n$
zero-one matrix avoiding an all-one $t$ by $s$ submatrix satisfies
\eqref{eq:all}, \eqref{eq:ones} and \eqref{eq:op} with
$c=\lambda^{1/t}$ and $N=n^{1/t}$, for $1<p\le\infty$ and
$1\le q\le t-1$ in the operator bound.
\end{theorem}

\begin{proof}
Write $R=R_h(\lambda)$, $C_j=C_j(\,\cdot\,;\lambda)$ and
$Q(u)=C_h(u)/(u-R)$. The right hand side of \eqref{eq:root}
is at least $2h-1$, so the solution exists. The test before shifting is
\[
 (u-R)Q(u)^2=C_h(u)Q(u).
\]
It is nonpositive on $[0,R]$. The coefficients of $Q$ in
$C_0,\ldots,C_{h-1}$ are positive. To see this, use
\eqref{eq:rec} to represent
multiplication by $u$ modulo $C_h$ in the orthonormal basis
$C_j/\sqrt{j!\lambda^j}$ by $J_h(\lambda)$. Since $(u-R)Q=C_h$, the coefficient
vector of $Q$ in this basis is a top eigenvector. Its last entry
is positive, so every entry is positive.

Products of Charlier polynomials have nonnegative coefficients in this
basis, by comparison of coefficients in
\[
 G_\lambda(u,z)G_\lambda(u,w)
    =e^{\lambda zw}G_\lambda(u,z+w+zw).
\]
In fact $C_h C_{h-1}$ has strictly positive coefficients in degrees
$1$ through $2h-1$. Taking $(zw)^i$ from the exponential, for
$0\le i\le h-1$, supplies every degree in
$[h-i,2h-1-2i]$ from the other factor. These intervals cover the
stated range. Orthogonality gives zero constant term for $C_hQ$.
Now apply \eqref{eq:shift} with $r=d-2h+1$, so that $R+r=s-1$.
\end{proof}

Before the shift this parameter is the Laguerre upper bound for
$T_{R,2h-1}$ in \cite[Theorem~1.1]{AH}. The identity \eqref{eq:gf} gives
$C_h(R;x)=h!L_h^{(R-h)}(x)$ in the usual Laguerre notation.
The first eigenvalue to reach $R$ as $x$ increases from zero is
the largest one, so $\lambda$ is the smallest positive Laguerre zero.
For the matrix bound we need the additional coefficient signs proved above.

For $h=1$ one gets $\lambda=s-d$. This is the leading term in the
rectangular estimate of \cite[Theorem~2]{Nik} with parameter $d-1$,
in the present orientation. For $h=2$ it becomes
\[
 \lambda=s-d+2-\sqrt{s-d+2}.
\]
Thus for $3\le d\le s-3$ as $n,m/n^{d/t}\to\infty$ we improve
the leading coefficient for this choice of parameter. Other choices
can be stronger in more unbalanced rectangles. The square bound uses
$d=t-1$, where the error in \eqref{eq:ones} is of relative order
$n^{-1/t}$. One should not use $d\ge t$ to infer a smaller leading
term for square matrices.

\paragraph{Example in degree five.}
For $K_{6,9}$, Kraaijevanger's nodes $1,2,4,5,8$ and his
quintic for $T_{8,5}$ \cite[Theorem~5.3(b)]{Kra} give
\begin{align*}
 F(u)&=(u-8)(u-1)(u-2)(u-4)(u-5),\\
 P(x)&=x^5-10x^4+50x^3-160x^2+320x-320.
\end{align*}
Here $P(x)$ is the expectation of $F$ at Poisson mean $x$.
The extra check is that $P^{(j)}(x)/j!$ is strictly positive
for $1\le j\le5$ at $x=T_{8,5}$. One can check this with small
rational numbers. In powers of $y=x-3$ we have
\[
 P(3+y)=y^5+5y^4+20y^3+20y^2+35y-17.
\]
Thus the positive root lies above $3$ and all five required
derivatives are positive there. Direct substitution places the
root in $(3.373345230669,3.373345230670)$. The shifted cubic
uses the larger value $T_{6,3}>3.518392$ under the sixth root.

The next grid has the same four interior nodes. Replacing $8$
by $9$ in $F$ gives the Poisson expectation $P_9$ with
\[
 P_9(4+y)=y^5+9y^4+40y^3+76y^2+72y-8.
\]
The identical sign argument works at its root $T_{9,5}>4$
\cite[Theorem~5.3(c)]{Kra}.

The dual bound proves optimality through degree five. In fact,
$T_{d+3,d}=T_{8,5}$ and $T_{d+4,d}=T_{9,5}$ for all $d\ge5$
by \cite[Theorem~5.3(b),(c)]{Kra}. Shifting the corresponding
quintic by $t-6$ therefore gives an optimal test of degree at most
$t-1$ for every $t\ge6$ with $s=t+3$ or $s=t+4$.

\section{Size of the improvement and limits of the method}\label{sec:range}

How much can we gain by varying the degree? For square matrices
take $d=t-1$ in Theorem~\ref{thm:roots} and
write $\lambda_h$ for the solution of
\[
 R_h(\lambda_h)=a+2h-2,\qquad a=s-t+1.
\]
For fixed $h$ let $\gamma_h$ denote the largest eigenvalue of the
$h$ by $h$ tridiagonal matrix with zero diagonal and off-diagonal
entries $\sqrt1,\ldots,\sqrt{h-1}$. As $a\to\infty$,
\begin{equation}\label{eq:fixedh}
 \lambda_h=a-\gamma_h\sqrt a+O_h(1).
\end{equation}
The diagonal perturbation has norm $h-1$, so Weyl's inequality gives
$R_h(x)=x+\gamma_h\sqrt x+O_h(1)$, and solving first to order
$O_h(\sqrt a)$ and substituting back proves the claim.
For instance $\gamma_2=1$ and $\gamma_3=\sqrt3$.
The saving in \eqref{eq:fixedh} is of order $\sqrt a$ for
each fixed $h\ge2$. Letting $h$ grow gives a larger gain.

\begin{corollary}\label{cor:half}
There is an absolute constant $C$ with the following property.
For all integers $a\ge2$ and $t\ge\max\{3,a\}$, set $s=t+a-1$.
There is a positive $\lambda\le a/2+C a^{1/3}$ such that the
square matrix bound \eqref{eq:rect} with $m=n$, the spectral
bound \eqref{eq:spec} and the edge bound \eqref{eq:ex} hold
with $c=\lambda^{1/t}$ as $n\to\infty$ for fixed $t,s$.
\end{corollary}

\begin{proof}
Take $h=\lfloor a/2\rfloor$, so that $2h\le t$. Apply
Theorem~\ref{thm:roots} with $d=t-1$ and use the same norm
argument as for Theorem~\ref{thm:graph}. It remains to bound
$\lambda_h$. Following the test-vector method of Barg and Nogin
\cite[Lemma~2]{BN}, we show that uniformly for $0\le x\le4h$,
\[
 R_h(x)=x+h+2\sqrt{xh}+O(h^{1/3}).
\]
Row sums give the upper bound. For the lower bound, on the last
$\ell=\lceil h^{1/3}\rceil$ coordinates use a vector proportional
to $\sin(\pi j/(\ell+1))$ for $1\le j\le\ell$. The diagonal is
at least $x+h-\ell$ and the off-diagonals are at least
$\sqrt{x(h-\ell)}$ there. This gives the lower bound
\[
 x+h-\ell+2\sqrt{x(h-\ell)}\cos(\pi/(\ell+1)).
\]
The loss in this Rayleigh lower bound is $O(\ell+h/\ell^2)$.
Since $\lambda_h\le R_h(\lambda_h)=a+2h-2\le4h$, the estimate
applies at $x=\lambda_h$. The lower bound on $R_h$ gives the
required upper bound on $\lambda_h$. Together the bounds yield
$(\sqrt{\lambda_h}+\sqrt h)^2=4h+O(h^{1/3})$ and
$\lambda_h=h+O(h^{1/3})$.
\end{proof}

These comparisons concern the coefficients for fixed forbidden graphs,
taking the graph order to infinity first. The constants in the errors
of Theorems~\ref{thm:main}--\ref{thm:graph} and~\ref{thm:transfer} are not asserted
to be uniform in $s,t$. In particular Corollary~\ref{cor:half}
halves the quantity inside a growing root, up to lower-order terms.

\subsection*{When can the leading coefficient improve?}

The obstruction comes from distributions on the allowed
intersection sizes. By Kraaijevanger's Theorems~2.1 and~5.1
\cite{Kra}, we have
\[
 T_{B,d}\le B-d+1,
 \qquad\text{with equality exactly when }d\le2
 \text{ or }d\ge B-1.
\]
Together with the strict positivity proved for the shifted cubic,
this characterizes the range of improvement.

\begin{proposition}\label{prop:limit}
For integers $s\ge t\ge3$, there exists a test \eqref{eq:test}
with $B=s-1$, degree at most $t-1$ and $\lambda<s-t+1$
if and only if $t\ge4$ and $s\ge t+2$.
\end{proposition}

\begin{proof}
The shifted cubic proves sufficiency. In the remaining cases
$T_{s-1,t-1}=s-t+1$, so the dual bound proves necessity.
We describe the obstructing laws explicitly, using the optimal
polynomials in \cite[Theorem~5.1]{Kra}.

For $t=3$, put mass $1/(s-1)$ at zero and the rest at $s-1$.
The first two factorial moments are $s-2$ and $(s-2)^2$.
For $s=t$ use the probability generating function
$\sum_{j=0}^{t-1}(z-1)^j/j!$. Its coefficient at $z^i$ is
$(i!)^{-1}\sum_{j=0}^{t-1-i}(-1)^j/j!\ge0$, and its derivatives
through order $t-1$ at one agree with those of $e^{z-1}$.
For $s=t+1$ use
\[
 H(z)=\sum_{j=0}^{t-1}\frac{2^j(z-1)^j}{j!}
                   +\frac{2^{t-1}(z-1)^t}{t!}.
\]
Here $H(1)=1$ and the factorial moments through order $t-1$ are
those of Poisson$(2)$. For $0\le i\le t$ put $k=t-i$. The coefficient
of $z^i$ divided by $2^i/i!$ is
\[
 \sum_{j=0}^{k-1}\frac{(-2)^j}{j!}
              +\frac{(-2)^k}{2k!}.
\]
For $k=0,\ldots,5$ these values are $1/2,0,0,1/3,0,1/5$.
For $k\ge6$ the expression averages two successive partial sums
of the exponential series, both positive by pairing terms after
the positive partial sum through degree five. In each case the
support lies in $\{0,\ldots,s-1\}$, so the dual observation proves
the assertion.
\end{proof}

The obstruction in Proposition~\ref{prop:limit} is local. The distributions just constructed need not
come from actual matrices. It remains possible that compatibility of the
intersection distributions for different choices of the $t-2$ rows
gives further restrictions. Even for $K_{4,7}$, where the cubic is
optimal in the stated class, the sharp extremal coefficient remains
undetermined by our argument.

\section*{Verification and disclosure}
The Lean supplement proves the leading terms of all three bounds
in \eqref{eq:rect}--\eqref{eq:ex} and their integer refinement, for every
pair of integers in the stated range. More precisely, for each
$C>c$ it proves \eqref{eq:rect} with coefficient $C$ and no error
term once $n$ and $m/n^{1-1/t}$ are sufficiently large, and
\eqref{eq:spec} and \eqref{eq:ex} with coefficients $C$ and $C/2$
for sufficiently large $n$. The formal proof uses trimming and a
separate eigenvector argument. The quantitative error terms, the
general operator estimate, the optimality claims and the
higher-degree results rely on the proofs above.

The accompanying script reproduces the numerical comparisons and
checks the polynomial examples, including both degree-five root
brackets, with rational arithmetic.

\medskip
\noindent The author used AI in the research, Lean formalization, verification and writing of this work.

\end{document}